\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage{enumitem}
\usepackage[letterpaper,hmargin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{1655A5}
\newcommand{\papertitle}{Signed prime Lambert sums and independence in arithmetic progressions}
\usepackage[colorlinks=true,allcolors=linkblue,
  pdftitle={\papertitle},pdfauthor={twinheterodox}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\norm}[1]{\lVert #1\rVert_2}
\title{\Large\papertitle}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{November 26, 2026}
\begin{document}
\maketitle
\vspace{-0.8\baselineskip}
\begin{abstract}
Assign a sign \(\varepsilon_p\in\{-1,1\}\) to each prime \(p\).
We prove that \(\sum_p\varepsilon_p/(2^p-1)\) is irrational for every
choice of signs. Tao and Teräväinen proved the all-positive case,
answering a question of Erdős. We also show that for each fixed modulus
\(d\ge2\), the sums of \(1/(2^p-1)\) over primes in the reduced residue classes,
together with \(1\), are linearly independent over \(\Q\). As \(d\)
varies, the class sums span an infinite-dimensional space over \(\Q\),
and refinement to a common modulus determines every rational relation
among them and \(1\).
\end{abstract}

\section{Signed sums and residue classes}\label{sec:intro}

Let \(\omega(n)\) count the distinct prime factors of \(n\). Expanding
each summand as a geometric series gives
\[
 \sum_{p\ \mathrm{prime}}\frac{1}{2^p-1}
 =\sum_{n\ge1}\frac{\omega(n)}{2^n}.
\]
Erdős asked whether the number on the right is irrational
\cite[p.~102]{erdos}. Pratt proved this under a quantitative prime
tuples conjecture \cite{pratt}, and Tao and Teräväinen proved it
unconditionally \cite[Theorem~1.3]{tt}. Separate the odd primes into
their two residue classes modulo four. Their two contributions have
irrational sum, since the term at \(p=2\) is \(1/3\). What happens if
we subtract the \(3\bmod4\) sum from the \(1\bmod4\) sum?

The difference is irrational. Give a minus sign to the primes
\(p\equiv3\bmod4\) and a plus sign to the rest. The signed sum in
Theorem~\ref{thm:signs} then equals the difference plus \(1/3\).

For \(d\ge2\) write \(G_d=(\Z/d\Z)^\times\). For \(a\in G_d\) let
\(C_a\) be the primes in the class \(a\bmod d\), and set
\[
 P_a(d)=\sum_{p\in C_a}\frac{1}{2^p-1}.
\]
\begin{theorem}\label{thm:main}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},ref=\thetheorem(\roman*),
                  leftmargin=*,nosep]
\item\label{thm:signs} For every assignment of signs
  \(\varepsilon_p\in\{-1,1\}\) to the primes,
  \(\sum_p\varepsilon_p/(2^p-1)\) is irrational.
\item\label{thm:classes} For each \(d\ge2\), the numbers \(1\) and
  \(P_a(d)\), \(a\in G_d\), are linearly independent over \(\Q\).
\end{enumerate}
\end{theorem}
Both parts follow from a criterion for bounded integer weights \(u_p\).
The sum \(\sum_p u_p/(2^p-1)\) is irrational if the primes with
\(u_p\ne0\) contribute at least a fixed positive fraction of
\(\sum_{p\le x}1/p\) for all sufficiently large \(x\). For signs,
every prime contributes. For a nonzero vector of class weights, the
support contains a whole reduced class, whose share tends to
\(1/\varphi(d)\).

Tao and Teräväinen suggest that their method might extend to other
sets resembling the primes \cite[discussion after Theorem~1.3]{tt}.
Each reduced class gives such a set. At modulus \(2^j\) there are
\(2^{j-1}\) independent class sums,
so the span across all moduli is infinite-dimensional. Passing to a
common modulus determines which combinations across moduli are rational
(Corollary~\ref{cor:refinement}).

Luca and Tachiya \cite{lt} proved the analogous independence statement
for Lambert series \(\sum_{n\ge1}a_n/(2^n-1)\) attached to independent
periodic rational sequences on all positive integers. For the sums
here, the coefficient of \(n\) also contains the indicator of primality.
It vanishes on arbitrarily long intervals of composite integers and
takes a nonzero value infinitely often in every class of nonzero weight,
so the coefficient sequence is aperiodic even after deleting a finite prefix.

\paragraph{Idea of the proof.}
Tao and Teräväinen combine the binary tails of their series at the
vertices of a cube of primes. Under the rationality assumption, the
expected distance from the resulting sum to the nearest integer tends
to zero. Its complex exponential therefore has mean tending to \(1\).
We first use their cube with a fixed vector of class weights.
In the actual sum, one integer sampled from an arithmetic progression
determines the residues at all the retained primes. In the model,
we draw a uniform residue modulo each of those primes independently.
Each prime contributes to the variance in proportion to the
\emph{square} of its weight, so opposite signs both contribute to the
fluctuations.
The angles contributed by individual primes tend uniformly to zero, so
the quadratic estimate for the cosine and independence bound the modulus
of the mean phase by \(\exp(-cV)\), where the total variance \(V\) tends
to infinity.

The issue in comparing the two means is the contribution of the
largest prime divisors, whose products can exceed the length of the
sampling interval. We count these divisors separately in each residue
class. Each count takes only finitely many values, so it can be recovered
exactly by interpolating bounded multiplicative functions. This allows
us to apply Tao and Teräväinen's two-point correlation estimate to all
the classes on the same sampling interval.

\section{Integer tails and the prime cube}\label{sec:cube}

Fix \(d\ge2\). Clearing denominators in a nontrivial rational
relation in Theorem~\ref{thm:classes} would give a nonzero vector of
integers \((w_a)_{a\in G_d}\) with \(S=\sum_a w_aP_a(d)\in\Z\).
Put \(w(p)=w_a\) on \(C_a\), \(w(p)=0\) for \(p\mid d\), and
\(J=\max_a|w_a|\). With \(A(m)=\sum_{p\mid m}w(p)\) we have
\begin{equation}\label{eq:digit}
 S=\sum_{m\ge1}2^{-m}A(m),\qquad
 S\in\Z\ \Longrightarrow\
 \sum_{h\ge1}2^{-h}A(n+h)\in\Z \quad(n\in\Z_{\ge0}).
\end{equation}
The geometric expansion converges absolutely since
\(|A(m)|\le J\omega(m)\). For the implication, multiply by \(2^n\)
and subtract the integer contributed by \(m\le n\). All constants in
what follows may depend on \(d\) and the fixed weights.

Following Tao and Teräväinen \cite[\S5, Lemma~5.2]{tt}, we take an
alternating sum over a cube of primes to cancel the first \(K\) terms of
several binary tails at once. For the parameters \(K,H,P\) chosen below,
their lemma supplies integers \(p_0,v_1,\ldots,v_K\) with \(|v_j|\le P\)
for which the \(2^K\) numbers
\(p_\epsilon=p_0+\sum_{j=1}^K\epsilon_j v_j\), \(\epsilon\in\{0,1\}^K\),
are distinct primes in \([P/2,P]\). Set
\(b_\epsilon=\sum_{j=1}^K j\epsilon_jv_j\). The \(k\)th tail term has shift
\[
 r_{\epsilon,k}=kp_\epsilon-b_\epsilon
       =kp_0+\sum_{j=1}^K(k-j)\epsilon_jv_j.
\]
For \(1\le k\le K\) the coefficient at \(j=k\) vanishes, so flipping
\(\epsilon_k\) leaves this shift fixed. The same lemma ensures that the
later shifts \(s_{\epsilon,h}=r_{\epsilon,K+h}\), \(1\le h\le H\),
are pairwise distinct.

Choose a large \(X\) and put
\(L=\log\log X\), \(t=\log L\), with natural logarithms throughout.
Take
\[
\begin{aligned}
 K&=\lfloor 2\log t/\log2\rfloor, & H&=\lfloor t^2\rfloor,
 & M&=2\lfloor L\rfloor,\quad H_+=\lfloor L^2\rfloor,\\
 P&=\exp(t^3), & R&=X^{1/L^2}, &Y&=X^{1/100}.
\end{aligned}
\]
Here \(\log\log Y-\log\log R=2t+O(1)\) and \(2^K\asymp t^2\).
Thus \((\log\log Y-\log\log R)/2^K\to0\), so averaging over the vertices
suppresses the primes between \(R\) and \(Y\). At the same time
\(2^K/L\to0\), so the primes below \(R\) can still supply a divergent
variance of order \(L/2^K\). Also \(R^{2M}=X^{o(1)}\), which
permits comparison of moments through degree \(M\).

Let \(Q\) be the product of the distinct primes dividing any nonzero
difference of the shifts \(s_{\epsilon,h}\) with \(1\le h\le H\) or
belonging to the cube \(\{p_\epsilon\}\).
Impose
\begin{equation}\label{eq:crt}
 n\equiv b_\epsilon\bmod p_\epsilon,\qquad
 n\equiv0\bmod p\quad(p\mid Q,\ p\notin\{p_\epsilon\}).
\end{equation}
The Chinese remainder theorem gives a single class. There are
\(O((2^KH)^2)\) near-shift differences and
\(|s_{\epsilon,h}|\ll(K+h)KP\), so the logarithm of the product
defining \(Q\) is \(O(t^{12})\). Thus \(Q\) and the absolute values of
all the near shifts are \((\log X)^{o(1)}\).

Write \(I_x=(x,2x]\cap\Z\). For now take any
\(N\in[X^{3/5},X^{9/10}]\) and draw \(n\) uniformly from the
class \eqref{eq:crt} in \(I_N\). Section~\ref{sec:large} will choose
one such scale for the largest prime factors. For each integer \(b\ge1\)
coprime to \(Q\) and each \(b\)-periodic function \(f\),
\begin{equation}\label{eq:periodic}
 \E f(n)=\frac1b\sum_{j\bmod b} f(j)
             +O\bigl(bQ\|f\|_\infty/N\bigr).
\end{equation}
Indeed, one block of \(b\) consecutive progression points covers every
residue modulo \(b\), and the progression has \(N/Q+O(1)\) points.

Suppose now that \(S\in\Z\). The integer tail from \eqref{eq:digit} at
\((n-b_\epsilon)/p_\epsilon\) is defined since \(n>b_\epsilon\).
Multiplication by a prime adds \(w(p)\) to \(A(m)\) exactly when
\(p\nmid m\). Use this identity at
\(m=(n-b_\epsilon)/p_\epsilon+k\), for which
\(p_\epsilon m=n+r_{\epsilon,k}\). We obtain
\begin{equation}\label{eq:dilate}
 \sum_{k\ge1}2^{-k}A(n+r_{\epsilon,k})\equiv
 -w(p_\epsilon)\sum_{k\ge1}2^{-k}
                   \ind_{p_\epsilon^2\mid n+r_{\epsilon,k}}\pmod1.
\end{equation}
Here \(w(p_\epsilon)\sum_{k\ge1}2^{-k}\) is an integer. Since
\(p_\epsilon\) divides \(Q\) exactly once, the square-divisibility
condition selects one residue modulo \(p_\epsilon\) in the index of the
progression. Its probability is \(1/p_\epsilon+O(Q/N)\), uniformly in \(k\).

Write \(\sigma_\epsilon=(-1)^{|\epsilon|}\). For \(1\le k\le K\),
vertices differing only in \(\epsilon_k\) have the same \(k\)th shift
and opposite signs, so their \(k\)th terms on the left of
\eqref{eq:dilate} cancel. For a two-dimensional
cube \(r_{\epsilon,1}=p_0-\epsilon_2v_2\) and
\(r_{\epsilon,2}=2p_0+\epsilon_1v_1\), so the two cancellations
take place in different coordinates.
The sum of the expected absolute errors on the right of
\eqref{eq:dilate} is \(O_J(2^K(P^{-1}+Q/N))=o(1)\).
Keeping the next \(H\) terms gives a random variable \(T\) with one
contribution for each prime,
\begin{equation}\label{eq:variables}
 X_p(n)=w(p)\sum_{h=1}^H\sum_{\epsilon}
      \sigma_\epsilon\,2^{-K-h}\ind_{p\mid n+s_{\epsilon,h}},
 \qquad T(n)=\sum_p X_p(n).
\end{equation}

The omitted tail has mean absolute value \(o(1)\). Indeed, for
\(H<h\le H_+\) each \(n+s_{\epsilon,h}\) is positive and at most
\(3X\). At most \(101\) prime divisors exceed \(Y\), and at most
\(O(\log Q)\) primes divide \(Q\). For any remaining prime \(p\le Y\),
counting one residue class along \eqref{eq:crt} gives divisibility probability
\(1/p+O(Q/N)\). Thus the expected number of prime factors is
\(O(1+\log Q+L+YQ/N)\). For \(h>H_+\), the deterministic bound
\(\omega(n+s_{\epsilon,h})\ll\log X+\log(h+1)\) suffices.
Summing \(2^{-K-h}\) over the \(2^K\) vertices and then over \(h\)
bounds the tail by
\[
 O_J\!\left(2^{-H}(1+t^{12}+L)
             +2^{-H_+}(\log X+\log(H_++1))\right)=o(1).
\]
Consequently, with \(e(y)=\exp(2\pi i y)\), \eqref{eq:dilate} and the Lipschitz
bound for \(e\) imply
\begin{equation}\label{eq:phase}
 \E e(T)=1+o(1).
\end{equation}

\section{Removing the large prime factors}\label{sec:large}

The terms \(X_p\) with \(p\mid Q\) are constant on \eqref{eq:crt} and together
supply a fixed phase. For \(p\nmid Q\) the shifts in \eqref{eq:variables} occupy
distinct residue classes modulo \(p\). At any residue \(j\bmod p\)
at most one summand in \(X_p(j)\) is nonzero. For a uniform
\(U_p\bmod p\) this gives
\begin{align}
 |X_p(j)|&\le J\,2^{-K-1}, \nonumber\\
 \E X_p(U_p)&=0,\qquad
 \E X_p(U_p)^2=\frac{w(p)^2(1-4^{-H})}{3\cdot 2^K p}.
 \label{eq:variance}
\end{align}
Here the signs sum to zero for each \(h\). On squaring, the
\(2^K\) terms for that \(h\) have the same magnitude, and
\(\sum_{h=1}^H4^{-h}=(1-4^{-H})/3\).

First consider \(R<p\le Y\). For large \(X\), every prime dividing
\(Q\) is below \(R\). For distinct \(p,p'\) in this range the uniform
mean of \(X_pX_{p'}\) modulo \(pp'\) is zero by the Chinese remainder
theorem. Summing the periodic-sampling errors from \eqref{eq:periodic} for all pairs
and for the diagonal in \eqref{eq:variance} gives
\[
 \E\left|\sum_{R<p\le Y}X_p(n)\right|^2
 \ll_J 2^{-K}\sum_{R<p\le Y}\frac1p+\frac{QY^4}{N}
 \ll_J \frac{1+t}{2^K}+X^{-0.56+o(1)}=o(1).
\]
The first error estimate uses at most \(Y^2\) ordered pairs of
period at most \(Y^2\). Mertens' theorem bounds the reciprocal sum.

For \(p>Y\), the product of two primes can exceed the sample length.
We instead count their contributions at each shifted integer. Put
\(\Lambda=(\log X)^{1/4}\) and define
\[
 D_a(m)=\#\{p\mid m:p>Y,\ p\in C_a\}.
\]
For \(1\le m\le3X\) the product of \(102\) primes above \(Y\) would
exceed \(3X\) for all sufficiently large \(X\). Consequently
\(D_a(m)\le101\). Tao and Teräväinen \cite[\S5.14]{tt} split the
very large primes into shorter ranges and estimate how often two prime
factors fall in the same range. Here the bounded range of \(D_a\)
lets us recover the class count exactly from multiplicative functions
to which a two-point estimate applies.

\begin{lemma}\label{lem:large}
There is an absolute \(c>0\) such that for every sufficiently large
\(X\) (depending on \(d\)) there is a real
\(N\in[X^{3/5},X^{9/10}]\) with the following property.
Let \(n\) be uniform on the integers of \(I_N\) in any one
residue class modulo \(B\le\Lambda^c\). For \(a,b\in G_d\)
and distinct integer shifts \(|r|,|s|\le\Lambda^c\),
\[
 \left|\E\bigl[(D_a(n+r)-\mu_a)(D_b(n+s)-\mu_b)\bigr]\right|
 \ll_d\Lambda^{-c},\qquad
 \mu_a=\frac{1}{|I_N|}\sum_{m\in I_N}D_a(m).
\]
The same \(N\) works for all these choices.
\end{lemma}

\begin{proof}
For each \(a\) and each of \(102\) distinct fixed numbers
\(z_j\in(0,1]\), let \(g_{a,j}(m)=z_j^{D_a(m)}\).
Since \(D_a\) adds on coprime arguments, the \(g_{a,j}\) are real,
\(1\)-bounded multiplicative functions. There are real
constants \(c_j\), independent of \(X\), such that
\begin{equation}\label{eq:interp}
 k=\sum_j c_jz_j^k\qquad(0\le k\le101).
\end{equation}
Indeed, interpolate the polynomial \(z^k\) at the \(102\) nodes and
differentiate at \(z=1\). Thus \eqref{eq:interp} recovers \(D_a\) exactly on the
whole range of integers that occurs in the lemma.

Tao and Teräväinen adapted Pilatte's decoupling estimate
\cite[Theorem~2.4 and Remark~2.6]{pilatte} to obtain their
correlation theorem \cite[Theorem~3.1]{tt}. Its equidistributed case
requires a bound on all arithmetic progressions. For \(g=g_{a,j}\)
write \(\delta_g(x)=|I_x|^{-1}\sum_{m\in I_x}g(m)\). Uniformly for
\(X^{0.4}\le x\le X\), any positive modulus \(v\), and any class \(b\bmod v\),
we need
\begin{equation}\label{eq:equi}
 \sum_{\substack{m\in I_x\\m\equiv b\bmod v}}g(m)
   =\frac{x}{v}\delta_g(x)+O(x/\Lambda).
\end{equation}
For \(v>\Lambda\) this follows by counting integers. For \(v\le\Lambda\),
expand \(g(m)\) over the squarefree divisors \(\ell\mid m\) supported on
primes in \(C_a\) above \(Y\). The coefficient of \(\ell\) is
\((z_j-1)^{\omega(\ell)}\), of absolute value at most one. Since
\((\ell,v)=1\), counting multiples of \(\ell\) in the progression and comparing
with \(1/v\) times the unrestricted count costs \(O(1)\) per divisor.

There are \(O(x/\log X)\) possible divisors \(\ell\le2x\). For \(\ell>1\)
write \(\ell=u p\), where \(p\) is its largest prime. For each eligible
\(u\le 2x/Y\), the bound \(\pi(y)\ll y/\log y\) gives
\(O(x/(u\log Y))\) choices of \(p\). Since \(u\) is squarefree and
all its prime factors exceed \(Y\), the sum of \(1/u\) is at most
\(\prod_{Y<p\le2X}(1+1/p)=O(1)\) by Mertens' theorem and
\(Y=X^{1/100}\). As \(\log Y=(\log X)/100\), the accumulated counting
error gives \eqref{eq:equi}. Replacing \(|I_x|\) by \(x\) costs \(O(1)\).
The other condition of \cite[Theorem~3.1(i)]{tt} asks for \(g(p)=1\)
when \(\exp((\log X)^{1/11})\le p\le\exp((\log X)^{1/10})\).
That interval lies below \(Y\).

Apply the theorem with parameter \(\Lambda\) to every ordered pair
\((g,g')\) of the \(102\varphi(d)\) test functions and to every \((g,1)\).
The functions may depend on \(X\) through \(Y\), but their number is fixed.
For each pair the exceptional set in \([\sqrt X,X]\) has logarithmic
measure \(O(\Lambda^{-c}\log X)\). Their union still has measure
\(o(\log X)\), whereas \([X^{3/5},X^{9/10}]\) has logarithmic
measure \(3\log X/10\). Choose \(N\) there outside the union.
The theorem bounds
\(\E[(g(n+r)-\delta_g(N))g'(n+s)]\) by \(O(\Lambda^{-c})\),
uniformly in the stated shifts and progression. Its normalization
\(B/N\) differs from the reciprocal progression count by a relative
\(O(B/N)\). Subtract the estimate with second function \(1\),
multiplied by \(\delta_{g'}(N)\). Applying \eqref{eq:interp} to both centered
factors proves the lemma.
\end{proof}

Choose the scale \(N\) supplied by Lemma~\ref{lem:large} for the rest
of the proof. The bounds for \(Q\) and the shifts in Section~\ref{sec:cube}
place the actual progression within its range. Fix a retained \(h\)
and a class \(C_a\). The sign sum annihilates \(\mu_a\), so write
\[
 V_{a,h}=2^{-K}\sum_\epsilon\sigma_\epsilon
                     (D_a(n+s_{\epsilon,h})-\mu_a).
\]
On squaring there are \(2^K\) diagonal terms, bounded by an absolute
constant each. For distinct vertices the shifts are different, so
Lemma~\ref{lem:large} bounds every off-diagonal term.
Thus \(\norm{V_{a,h}}^2\ll 2^{-K}+\Lambda^{-c}=o(1)\) uniformly
in \(h\) and \(a\). The weighted sum over all these primes is exactly
\(\sum_{a\in G_d}w_a\sum_{h=1}^H2^{-h}V_{a,h}\). Since \(d\) is fixed,
the triangle inequality
in \(L^2\) and \(\sum 2^{-h}\le1\) show that its \(L^2\) norm
tends to zero.

It remains to examine
\(\mathcal P=\{p\le R:p\nmid Q\}\) and
\(T_1=\sum_{p\in\mathcal P}X_p(n)\). Taking moduli eliminates
the fixed phase from \(p\mid Q\). The discarded terms have mean
absolute value \(o(1)\), so \eqref{eq:phase} gives
\begin{equation}\label{eq:one}
        |\E e(T_1)|=1+o(1).
\end{equation}

\section{Independent residues and the variance}\label{sec:model}

Take independent \(U_p\), uniform modulo \(p\), for \(p\in\mathcal P\).
Write \(Z_p=X_p(U_p)\), \(T_*=\sum Z_p\), and
\(V=\sum\Var(Z_p)\). Equation~\eqref{eq:variance} is exact in
this model. Taking logarithms in Williams's Mertens theorem gives
the reciprocal-prime sum in each reduced class \cite[Theorem~1]{williams}.
Omitting the primes dividing \(Q\) costs at most
\(J^2\sum_{p\le Q}1/p\ll_J 1+\log\log(3Q)\). Hence
\begin{equation}\label{eq:mass}
 \sum_{p\in\mathcal P}\frac{w(p)^2}{p}
  =\left(\frac{1}{\varphi(d)}\sum_{a\in G_d}w_a^2\right)\log\log R
       +O_{d,J}\bigl(1+\log\log(3Q)\bigr).
\end{equation}
The coefficient of \(\log\log R\) is positive for every nonzero
vector of class weights. Since \(\log\log R=L-2t\) and
\(\log\log(3Q)=O(\log t)\), we obtain
\[
 V\sim \frac{\sum_{a\in G_d}w_a^2}{3\varphi(d)}
            \frac{L}{2^K}\longrightarrow\infty,\qquad V=o(M).
\]
The divergence will force cancellation in the independent model.
The upper bound \(V=o(M)\) will allow us to transfer that cancellation
using only \(M\) moments.

\begin{remark}[Bounded integer weights]
For bounded integer weights \(u_p\), the sum \(\sum_p u_p/(2^p-1)\)
is irrational whenever \(\sum_{p\le x}u_p^2/p\ge\eta\log\log x\)
for some \(\eta>0\) and all sufficiently large \(x\). On the support,
\(1\le u_p^2\le(\sup_q |u_q|)^2\), so Mertens' theorem identifies
this condition with the one in the introduction. In
Theorem~\ref{thm:signs}, \(u_p^2=1\) at every prime.

If the Lambert sum had denominator \(b\), the weights \(w(p)=b u_p\)
would give the integer tails in \eqref{eq:digit}. The divisor count
for \eqref{eq:equi} allows any subset of the primes above \(Y\), so
the proof of Lemma~\ref{lem:large} gives one sampling interval for the
finitely many nonempty level sets \(\{p:u_p=j\}\).
Omitting \(p\mid Q\) costs \(O_{b,u}(1+\log\log(3Q))=o(L)\).
The lower bound at \(R\) and Mertens' upper bound now give
\(V\asymp_{b,u}L/2^K\) by \eqref{eq:variance}. The cube estimates
use only integrality and boundedness of the weights, and the argument
below applies since \(V\to\infty\) and \(V=o(M)\).
\end{remark}

To compare characteristic functions we use that \(M\) is even. For any ordered
\(m\)-tuple of primes in \(\mathcal P\), its product of variables
has period \(b=\prod_{p\ \mathrm{distinct}}p\le R^m\).
Its uniform mean modulo \(b\) agrees exactly with its expectation
in the model. Repeated occurrences of a prime use the same residue
\(U_p\). By \eqref{eq:variance} the product is bounded by one for
all sufficiently large \(X\). There are at most \(R^m\) ordered
tuples, hence \eqref{eq:periodic} gives, uniformly for \(0\le m\le M\),
\[
 \bigl|\E T_1^m-\E T_*^m\bigr|\ll QR^{2M}/N=o(1).
\]

Put \(\theta_0=2\pi\exp(1)\). For either \(\theta=\pm\theta_0\), centering and
\(|Z_p|\le J2^{-K-1}\) imply
\(\E\exp(\theta Z_p)\le\exp(C\theta^2\Var(Z_p))\) for large \(X\),
by the real Taylor estimate on a bounded interval. Independence
and \(y^M/M!\le\exp(|y|)\) therefore give
\[
 \frac{(2\pi)^M}{M!}\E T_*^M
   \le \exp(-M)\sum_{\theta=\pm\theta_0}\E\exp(\theta T_*)
   \le 2\exp(-M+O(V))=o(1).
\]
Expand \(e(T_1)\) and \(e(T_*)\) to degree \(M-1\). The discrepancies
of the polynomial terms sum to \(O(e^{2\pi}QR^{2M}/N)\).
The Taylor remainder for a real argument \(x\) is bounded by
\((2\pi|x|)^M/M!\). The last display and the same moment comparison
at the even degree \(M\) bound both expected remainders by \(o(1)\).
In particular \(\E e(T_1)=\E e(T_*)+o(1)\).

Finally let \(Z'_p\) be an independent copy of \(Z_p\).
Since \(|Z_p-Z'_p|\le J2^{-K}\), the elementary inequality
\(1-\cos(2\pi x)\gg x^2\) for \(|x|\le1/4\) gives
\[
 |\E e(Z_p)|^2=\E\cos(2\pi(Z_p-Z'_p))
       \le \exp(-c_0\Var(Z_p))
\]
with an absolute \(c_0>0\). Independence yields
\(|\E e(T_*)|\le\exp(-c_0 V/2)\to0\).
This contradicts \eqref{eq:one} and proves Theorem~\ref{thm:main}.
\hfill\(\square\)

\section{Refining the modulus}\label{sec:refine}

Theorem~\ref{thm:classes} also describes all rational combinations of sums
with different moduli. For example, \(P_1(4)=P_1(8)+P_5(8)\).
When the larger modulus has an additional prime factor, a finite
correction can appear. The primes congruent to \(2\bmod3\) consist of
\(2\) itself and the primes congruent to \(5\bmod6\), so
\(P_2(3)-P_5(6)=1/3\).

\begin{corollary}\label{cor:refinement}
Let \(d_1,\ldots,d_k\ge2\), let \(a_i\in G_{d_i}\), and let
\(c_1,\ldots,c_k\in\Q\). Set \(D=\mathrm{lcm}(d_1,\ldots,d_k)\) and
define the periodic weight on all integers by
\[
 W(n)=\sum_{i=1}^k c_i\,\ind_{n\equiv a_i\bmod d_i}.
\]
Then \(\sum_i c_iP_{a_i}(d_i)\) is rational if and only if
\(W(b)=0\) for every \(b\in G_D\). In that case its value is
\(\sum_{p\mid D} W(p)/(2^p-1)\), summed over the distinct prime
divisors of \(D\).
\end{corollary}
\begin{proof}
Partition the primes coprime to \(D\) by their classes modulo \(D\).
This gives the exact identity
\[
 \sum_i c_iP_{a_i}(d_i)
   =\sum_{b\in G_D}W(b)P_b(D)+\sum_{p\mid D}\frac{W(p)}{2^p-1}.
\]
The second term is rational. By Theorem~\ref{thm:classes} at modulus \(D\),
the first is rational precisely when all its coefficients vanish.
\end{proof}

\section*{Verification}

Two AI collaborators independently reviewed the mathematics of the
initial November 26, 2026 manuscript, including the results now stated as
Theorem~\ref{thm:classes} and
Corollary~\ref{cor:refinement}. Both checked the correlation estimate
on the chosen progression, the signed second moments and the transfer
to independent residues, taking the cited results of Tao and Teräväinen
and of Williams as inputs. One also reviewed the exposition and the
comparison with earlier work. A separate audit of that manuscript
derived the bounded-weight criterion and its consequence for arbitrary
signs, Theorem~\ref{thm:signs}, and independently reproduced the finite
checks below. A subsequent exposition review covered the November 26
revision featuring the arbitrary-sign result.

From the root of the source bundle, \texttt{python3 checks/check\_identities.py}
reproduces the finite arithmetic. It checks \eqref{eq:interp} on all
\(102\) monomials, mixed moments on a complete system of residues
modulo \(11\cdot13\), and the square-divisibility counts in
\eqref{eq:dilate} on a four-vertex cube. With \(p_0=11\) and
\((v_1,v_2)=(2,6)\), the vertices are \(11,13,17,19\). Set \(K=H=2\)
and assign weights \(1\) and \(-1\) to the primes \(37\) and \(43\),
respectively. Over all
\(37\cdot43\) residue pairs the second moment of their sum is
\(\tfrac5{64}(\tfrac1{37}+\tfrac1{43})=\tfrac{25}{6364}\), as
predicted by \eqref{eq:variance}.

\end{document}